\documentclass[a4paper,11pt]{article}
\usepackage[margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage{tikz}
\usepackage[font=small,labelfont=bf,hypcap=false]{caption}
\definecolor{teal}{HTML}{075D65}
\definecolor{rust}{HTML}{A84819}
\usepackage[colorlinks,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Exponentially many simple tilings with the same equal-perimeter rectangles},pdfauthor={Fabien Stepho}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\st}{\mathsf T}

\newcommand{\paperdate}{1 January 2027}
\begin{document}
\begin{center}
{\LARGE\bfseries Exponentially many simple tilings with\\[3pt] the same equal-perimeter rectangles\par}
\vspace{10pt}
{\large Fabien Stepho}\\[2pt]
Independent researcher, France \quad
\href{https://orcid.org/0009-0006-6271-2275}{ORCID 0009-0006-6271-2275}\\
\href{mailto:stepho.fabien.research@gmail.com}{\texttt{stepho.fabien.research@gmail.com}}\\[2pt]
\paperdate\quad$\cdot$\quad\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
\end{center}
\begin{abstract}
One set of $8m-1$ pairwise noncongruent rectangles of equal perimeter can tile the same frame in at least $2^{m-1}$ ways up to symmetry, for every $m\ge2$. Each tile keeps its orientation and vertical position. Every tiling is simple, meaning that no proper subset of two or more tiles forms a rectangle. We obtain the choices by folding a Fibonacci sequence into three rows. Separately, for every frame of aspect ratio $r\ge1$ and every integer $N\ge25\,000\,000r$, we construct a simple tiling by $N$ such rectangles with all tile aspect ratios below 13. A linear dependence on $r$ is necessary. For the square, simple tilings exist for every $N\ge9$.
\end{abstract}

\noindent Look for the black tile in Figure~\ref{four}. Its left edge moves by $1045$ units between the first two drawings. Call the lettered tiles \emph{posts}. One upper post changes sides. Three lower posts change sides together. Their widths add up to the width of the upper post,
\[
 3+55+987=1045.
\]
A second group gives another choice since $8+21+2584=2613$. Either change can be made with or without the other. How many such choices can coexist if we forbid every smaller rectangular block?

\begin{center}
\begin{tikzpicture}[x=3.09091mm,y=3.1mm,line width=.35pt]
\draw[fill=black!15] (0,0) rectangle (1,10) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (1,0) rectangle (11,1);
\draw[fill=teal!25] (10,1) rectangle (11,10) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (1,1) rectangle (10,2);
\draw[fill=rust!23] (9,2) rectangle (10,10) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=white] (1,2) rectangle (9,3);
\draw[fill=rust!23] (8,3) rectangle (9,10) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=white] (1,3) rectangle (8,4);
\draw[fill=teal!25] (7,4) rectangle (8,10) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (1,4) rectangle (7,5);
\draw[fill=black!15] (1,5) rectangle (2,10) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (2,5) rectangle (7,6);
\draw[fill=black!15] (2,6) rectangle (3,10) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (3,6) rectangle (7,7);
\draw[fill=teal!25] (5,7) rectangle (7,10) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (3,7) rectangle (5,8);
\draw[fill=rust!23] (4,8) rectangle (5,10) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=black!15] (0,10) rectangle (3,16) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (3,14) rectangle (11,16);
\draw[fill=teal!25] (6,10) rectangle (11,14) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (3,12) rectangle (6,14);
\draw[fill=rust!23] (4,10) rectangle (6,12) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=black!85] (3,8) rectangle (4,12);
\node[below] at (5.5,0) {\small $x=522$};
\end{tikzpicture}\hfill%
\begin{tikzpicture}[x=3.09091mm,y=3.1mm,line width=.35pt]
\draw[fill=black!15] (0,0) rectangle (1,10) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (1,0) rectangle (11,1);
\draw[fill=teal!25] (1,1) rectangle (2,10) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (2,1) rectangle (11,2);
\draw[fill=rust!23] (10,2) rectangle (11,10) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=white] (2,2) rectangle (10,3);
\draw[fill=rust!23] (9,3) rectangle (10,10) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=white] (2,3) rectangle (9,4);
\draw[fill=teal!25] (2,4) rectangle (3,10) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (3,4) rectangle (9,5);
\draw[fill=black!15] (3,5) rectangle (4,10) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (4,5) rectangle (9,6);
\draw[fill=black!15] (4,6) rectangle (6,10) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (6,6) rectangle (9,7);
\draw[fill=teal!25] (6,7) rectangle (7,10) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (7,7) rectangle (9,8);
\draw[fill=rust!23] (8,8) rectangle (9,10) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=black!15] (0,10) rectangle (5,16) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (5,14) rectangle (11,16);
\draw[fill=teal!25] (5,10) rectangle (7,14) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (7,12) rectangle (11,14);
\draw[fill=rust!23] (8,10) rectangle (11,12) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=black!85] (7,8) rectangle (8,12);
\node[below] at (5.5,0) {\small $x=1567$};
\end{tikzpicture}\hfill%
\begin{tikzpicture}[x=3.09091mm,y=3.1mm,line width=.35pt]
\draw[fill=black!15] (0,0) rectangle (1,10) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (1,0) rectangle (11,1);
\draw[fill=teal!25] (10,1) rectangle (11,10) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (1,1) rectangle (10,2);
\draw[fill=rust!23] (1,2) rectangle (2,10) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=white] (2,2) rectangle (10,3);
\draw[fill=rust!23] (2,3) rectangle (3,10) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=white] (3,3) rectangle (10,4);
\draw[fill=teal!25] (9,4) rectangle (10,10) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (3,4) rectangle (9,5);
\draw[fill=black!15] (3,5) rectangle (4,10) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (4,5) rectangle (9,6);
\draw[fill=black!15] (4,6) rectangle (6,10) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (6,6) rectangle (9,7);
\draw[fill=teal!25] (8,7) rectangle (9,10) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (6,7) rectangle (8,8);
\draw[fill=rust!23] (6,8) rectangle (7,10) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=black!15] (0,10) rectangle (5,16) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (5,14) rectangle (11,16);
\draw[fill=teal!25] (8,10) rectangle (11,14) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (5,12) rectangle (8,14);
\draw[fill=rust!23] (5,10) rectangle (7,12) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=black!85] (7,8) rectangle (8,12);
\node[below] at (5.5,0) {\small $x=3135$};
\end{tikzpicture}\hfill%
\begin{tikzpicture}[x=2.83333mm,y=3.1mm,line width=.35pt]
\draw[fill=black!15] (0,0) rectangle (1,10) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (1,0) rectangle (12,1);
\draw[fill=teal!25] (1,1) rectangle (2,10) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (2,1) rectangle (12,2);
\draw[fill=rust!23] (2,2) rectangle (3,10) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=white] (3,2) rectangle (12,3);
\draw[fill=rust!23] (3,3) rectangle (4,10) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=white] (4,3) rectangle (12,4);
\draw[fill=teal!25] (4,4) rectangle (5,10) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (5,4) rectangle (12,5);
\draw[fill=black!15] (5,5) rectangle (6,10) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (6,5) rectangle (12,6);
\draw[fill=black!15] (6,6) rectangle (8,10) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (8,6) rectangle (12,7);
\draw[fill=teal!25] (8,7) rectangle (10,10) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (10,7) rectangle (12,8);
\draw[fill=rust!23] (10,8) rectangle (11,10) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=black!15] (0,10) rectangle (7,16) node[midway,inner sep=0pt] {\scriptsize\textsf{A}};
\draw[fill=white] (7,14) rectangle (12,16);
\draw[fill=teal!25] (7,10) rectangle (9,14) node[midway,inner sep=0pt] {\scriptsize\textsf{B}};
\draw[fill=white] (9,12) rectangle (12,14);
\draw[fill=rust!23] (9,10) rectangle (11,12) node[midway,inner sep=0pt] {\scriptsize\textsf{C}};
\draw[fill=black!85] (11,8) rectangle (12,12);
\node[below] at (6.0,0) {\small $x=4180$};
\end{tikzpicture}
\captionof{figure}{Four simple tilings of a $4688\times8855$ frame with the same 23 tiles of perimeter $9378$. The four posts with a given letter lie on the same side of the black bridge. Group A stays on the left. The numbers give the left edge of the bridge in the original coordinates. We have respaced the grid lines in each drawing to show all contacts. Lengths are not to scale.}\label{four}
\end{center}

\newpage
\section{How many ways can one set fit?}

A tiling is a finite family of closed rectangles with positive area and pairwise disjoint interiors whose union is the given rectangle, the \emph{frame}. Tiles have the directions of the frame. A tile along the frame shares its directions. A path through the interior can avoid all vertices and cross sides transversely, and sharing a side segment fixes both directions. Crosses and T-junctions are allowed. We measure aspect ratio as longer side divided by shorter side.

Throughout, tiles have the same semiperimeter $S$ and are pairwise noncongruent, allowing rotation in this comparison. Equivalently, their areas are distinct, since a tile of width $w$ has area $w(S-w)$. A \emph{block} is a rectangular union of at least two whole tiles. A tiling is \emph{simple} if the frame is its only block. We identify tilings related by a symmetry of the frame.

\begin{thm}\label{many}
For each integer $m\ge2$ there is a frame of width $W$ and height $H$, with $W<H<2W$, and a single set of $8m-1$ tiles giving at least $2^{m-1}$ inequivalent simple tilings of that frame. All coordinates are integers. Each tile has the same width, height and lower ordinate in every tiling.
\end{thm}

Thus 167 tiles suffice for $1\,048\,576$ arrangements. The ordinates refer to the finished tilings. In the first two drawings of Figure~\ref{four}, a horizontal line through the black tile and the upper B post meets them in opposite orders. Horizontal slides would preserve their order.

Three comparisons help isolate the role of simplicity and equal perimeters.

\paragraph{The same pieces at the same levels.} Brooks, Smith, Stone and Tutte \cite[\S7.1, Fig.~2]{B} show two simple tilings of a $112\times75$ rectangle with the same thirteen squares. Each square keeps its vertical position. So do the 22 squares in drawings B and C of Courtney's triple \cite[pp.~39--40, Figs.~6.4--6.5]{C}. Distinct squares have different perimeters.

\paragraph{Many simple tilings.} Chung, Gilbert, Graham, Shearer and van Lint \cite[pp.~287--288, Figs.~4--5]{CG} obtain exponentially many simple tilings by mixing two seven-tile patterns in arbitrary order. Fixing how many times each pattern occurs even preserves the multiset of tile shapes. Their patterns have repeated shapes and unequal perimeters.

\paragraph{Many equal-perimeter tilings.} For each $n\ge40$, Zixuan He \cite[Theorem~2, \S3]{HL} constructs a frame with $3n$ rectangular cells of nine tiles each. Independently reflecting each cell's contents in its vertical axis preserves all ordinates and gives exponentially many arrangements, even after allowing for the at most eight frame symmetries. Each reflection changes its cell. Otherwise the distinct tiles would all be centred on its axis and would each have to fill its width. Every cell is a proper block.

Nandakumar \cite[\S3, pp.~4--6]{N} reports finding no set of equal-perimeter rectangles of different areas that gives two rectangular layouts. He also suggests that a square with rational tile dimensions might be impossible, as might arbitrarily large tile counts. His second question counts distinct outer perimeters. All the tilings in Theorem~\ref{many} contribute just one such perimeter. We use two interlocking staircases. For a Fibonacci staircase giving individual equal-perimeter tilings see Kravatskiy \cite[\S3]{K}.

\subsection{Prescribing other features}

The bottom left post of Figure~\ref{four} measures $1\times4688$. Its aspect ratio grows without bound as $m$ increases, and the frame dimensions depend on $m$. With a different construction we can prescribe the frame and the tile count while keeping the shapes under control.

\begin{thm}\label{shape}
Let $r\ge1$ be real. For every integer $N\ge25\,000\,000r$, every frame of aspect ratio $r$ admits a simple tiling by $N$ tiles, all of aspect ratio strictly less than 13. For rational $r$ a common rescaling gives integral coordinates.
\end{thm}

Denkta\c{s} \cite[Theorem~1 and \S\S5--7]{D} realizes every count from seven on in a suitable frame, and every frame with a suitable count. He gives intervals of ratios at specified counts and proves that the minimum count grows linearly with $r$, with $N>r/2+2$. As we explain below, his examples for prescribed frames already give simplicity and a uniform shape bound. Theorem~\ref{shape} allows us to prescribe \emph{every} count from a linear threshold on, with an explicit bound of 13. One cannot replace 13 by 2. At fixed semiperimeter, decreasing the shorter side increases the longer one. The sorted pairs of side lengths are therefore incomparable under coordinatewise comparison, so the obstruction of Zixuan He \cite[Theorem~1]{HG} applies.

The following bound strengthens the necessary condition on $N$.

\begin{prop}\label{cost}
In any tiling of width $W$ and height $H$ with $N>1$, even without simplicity,
\[
 4W<NS,\qquad 8W<3NH.
\]
In particular $8r<3N$, taking $W$ to be the longer side.
\end{prop}

\begin{thm}\label{simple}
A square has a simple tiling with $N>1$ tiles if and only if $N\ge9$. The construction can be scaled to integer coordinates.
\end{thm}

Jandhyala \cite[Theorem~1]{J} proves the exclusion up to eight and classifies the solutions with nine tiles. In particular his square of side 84 is already simple, as can be checked directly from the coordinates in his Table~1. We construct simple tilings for every admissible count.

Here are two simple tilings of a square of side 268. Each column gives one tile of width $w$ and height $187-w$. Its lower left corner is $(x_A,y)$ in A and $(x_B,y)$ in B. Only in A does the $7\times180$ tile occupy a corner.
\begin{center}
\small\setlength{\tabcolsep}{4.4pt}
\begin{tabular}{@{}l*{13}{r}@{}}
\toprule
$w$ & 4 & 6 & 7 & 32 & 33 & 92 & 94 & 99 & 100 & 127 & 128 & 159 & 161 \\
$y$ & 0 & 0 & 88 & 28 & 88 & 88 & 88 & 0 & 181 & 28 & 183 & 0 & 242 \\
$x_A$ & 165 & 0 & 261 & 133 & 100 & 169 & 6 & 169 & 0 & 6 & 133 & 6 & 100 \\
$x_B$ & 0 & 262 & 161 & 4 & 128 & 36 & 168 & 163 & 168 & 36 & 0 & 4 & 0 \\
\bottomrule
\end{tabular}
\end{center}
To check simplicity, try rectangles with a tile corner of the corresponding type at each corner. Excluding single tiles and the frame leaves none in B and four in A. In all four, the horizontal edge at height 88 cuts through the tile of width 4.

Theorems~\ref{shape} and~\ref{simple} guarantee one simple tiling. Can one obtain exponentially many simple tilings of the same set while keeping all tile aspect ratios bounded? Can one do so in squares?

\subsection{One observation for all three constructions}\label{minimal}

Choose an inclusion-minimal block. No tile in it spans its width. Removing such a tile would leave one or two nonempty rectangles, each a single tile by minimality. It would have the same width as the removed tile, hence be congruent to it. The same holds for height. In particular \emph{every side of a minimal block meets at least two tiles of the block along segments of positive length.}

Here is a useful consequence. Suppose that at every interior abscissa of a vertical tile edge, some tile straddles the vertical line and every tile straddling it touches the floor or ceiling. Then the tiling is simple. Indeed no vertical line through the interior of a minimal block can cut it in two along tile edges. Each part would be a smaller block or a tile of full block height. At a junction of two tiles along the base of the block, a tile in the block must therefore straddle the vertical line. It cannot reach the floor, so it reaches the ceiling. The upper edge similarly forces the floor. A full-height block cannot have an interior flank, since some tile would straddle it.

Apply this criterion to the strips used for prescribed frames in \cite[\S\S3--6]{D}. At each ordinary event just one tile extends across the vertical line, on the top or bottom. At the closing events $x,x+u,x+r$ in the notation of \cite[\S3]{D}, the same flank survives the first two, and the opposite flank crosses the last. These are all the interior edge abscissae. No extra full-height tile is appended in the prescribed-frame construction. Its two remaining templates preserve the coordinate ranks of a seven-tile layout and the side-84 square. The former is simple by the minimum of seven in \cite[Theorem~1]{D}. Preserving ranks preserves blocks.

This gives a simple tiling with $O(r)$ tiles and a uniform bound on their aspect ratios. For long strips the table on p.~5 of \cite{D} and affine dependence on height bound the shorter sides away from zero at unit semiperimeter. On $[1,28/5]$ the valid ratios in each template form open sets relative to this interval. Indeed $W(H)/H$ has a continuous inverse there and the exclusions are finite. Near each valid instance the minimum side stays above half its value by continuity. A finite subcover gives a common positive lower bound. This argument leaves the count free.

\section{Folding a staircase into three rows}\label{folding}

\subsection{The choice of widths}

Write $F_0=0$, $F_1=1$, $F_{k+2}=F_{k+1}+F_k$. Set
\[
 a_i=F_{2i+1},\qquad U_i=F_{2i+2}\qquad(i\ge0).
\]
The two rules for building a staircase are
\[
 a_{i+1}=a_i+U_i,\qquad U_{i+1}-U_i=a_{i+1}.
\]
The first makes $a_i$ one plus the combined widths of the first $i$ lower posts. The second determines how high to make the bar beside each post.

Put $n=3m$. Use $U_0,\ldots,U_{n-1}$ for the lower posts. Write the list in three rows, reversing the middle one. The upper post widths $V_j$ are the column sums. For $m=3$ this gives
\[
\begin{array}{c|rrr}
 &\mathrm A &\mathrm B &\mathrm C\\ \hline
 U_j&1&3&8\\
 U_{2m-1-j}&144&55&21\\
 U_{2m+j}&377&987&2584\\ \hline
 V_j&522&1045&2613
\end{array}
\]
Why reverse a row? In general, for $0\le j<m$ put
\[
 V_j=U_j+U_{2m-1-j}+U_{2m+j},\qquad
 B_j=1+\sum_{k<j} V_k.
\]
Also define $B_m$ by the same sum. Telescoping the three rows gives
\[
 B_j=a_j-a_{2m-j}+a_{2m+j},\qquad B_0=1,\quad B_m=a_n.
\]
The negative term is exactly the contribution of the reversed row to $V_j-V_{j-1}$. Thus $V_j-V_{j-1}=B_j$ for $1\le j<m$. Both lists obey the staircase rules and use the same total width.

\subsection{A single tile closes both openings}

Put $D=a_n$, $X=U_{n-1}$, $Y=V_{m-1}$. Our dimensions are
\[
 S=(D+X+Y)/2,\qquad W=S-1,\qquad H=2S-1-V_0.
\]
We check below that $1<V_0<Y<D<S$, so $W<H<2W$. Double all lengths if necessary to clear the denominator. The description below uses the original scale.

For each column choose left or right. Use this side for all four posts in that column. The lower and upper staircases meet at height $c=S-1$.

\paragraph{From the floor.} At step $i$ the available width is $S-a_i$ at level $U_i-1$. Put a post of width $U_i$ against the chosen side of the available interval. It rises to $c$ and has height $S-U_i$. Unless this is the last post, fill the width $S-a_{i+1}$ beside it with a bar of height $a_{i+1}$. Its top is at $U_{i+1}-1$, as needed for the next step.

\paragraph{From the ceiling.} Do the same with $V_j,B_j$ in place of $U_i,a_i$. At step $j$ the distance from the ceiling is $V_j-V_0$. Each post descends to $c$, and again we omit the last bar.

\paragraph{The bridge.} Both openings have width $R=S-D$. Their left edges coincide because the sum of the left post widths is the same above and below. Their heights $S-X$ and $S-Y$ add to $D$. One tile of dimensions $R\times D$ fills both. At each step we have cut rectangles from the available region, so the resulting tiles cover exactly, with disjoint interiors. There are
\[
 (2n-1)+(2m-1)+1=8m-1
\]
tiles. The choices have affected only their horizontal positions.

\subsection{Distinguishing the tiles}\label{fibsizes}

It suffices to order the shorter sides. Write $x=F_{6m}=X$, $p=F_{6m-1}$, $q=F_{6m-2}$ and $z=F_{2m}+F_{2m+2}$. Then
\[
 x=p+q,\qquad D=x+p,\qquad Y=x+z,\qquad R=(q+z)/2.
\]
Since $z<F_{2m+3}\le q$, we have $0<R<q$ and $X<Y<D<S$. The last posts have shorter sides
\[
 p<S-Y<S-X<S/2,
\]
where the two outside inequalities both follow from $x>p+z$.

The remaining lower posts and bars give $F_2,F_3,\ldots,F_{6m-1}=p$ in order. Each upper post other than the last, together with its bar, fits into a separate gap. For $1\le i<m$,
\[
 F_{4m+2i}<V_{i-1}<B_i<F_{4m+2i+1}.
\]
Use the last summand of $V_{i-1}$, then $B_i=B_{i-1}+V_{i-1}$, then $a_i<a_{2m-i}$ in the formula for $B_i$. All these lengths lie below $S/2$.

Only the bridge remains. Its shorter side satisfies
\[
 R=F_{6m-4}+\frac{F_{6m-5}+z}{2}
  =F_{6m-3}-\frac{F_{6m-5}-z}{2}.
\]
For $m=2$ this gives $21<33<34$, with no upper pair in that gap. For $m=3$ we have $377<508<522<523<610$. For $m\ge4$ put $T=F_{2m+7}$. Then $z<T$ and $F_{6m-5}\ge F_{2m+11}>4T$, so $R$ lies more than $T$ from either end of this Fibonacci gap. The only upper pair there, of index $i=m-2$, satisfies
\[
 V_{m-3}-F_{6m-4}=U_{m-3}+U_{m+2}<T,\qquad
 F_{6m-3}-B_{m-2}=a_{m+2}-a_{m-2}<T.
\]
Hence $V_{m-3}<R<B_{m-2}$. This accounts for every tile.

\subsection{Reading a block from its two edges}

Take a minimal block as in Section~\ref{minimal}. At least two tiles start along its lower edge. Above $c$ only upper bars start, all at different levels. Below $c$ the only pairs starting together are a lower post and its bar, or the last lower post and the bridge. Each pair includes a post reaching $c$. The reverse description holds at the upper edge.

Thus the lower edge lies at or below $c$ and the upper edge at or above $c$. Equality at either edge would make a post from the opposite edge span the height of the block. The block therefore crosses $c$.

At each edge the two tiles described above are adjacent and exhaust that edge. At the floor the width is $W$. At every later start it is the width of the preceding lower bar. From above the possible widths are $W$ and the widths of upper bars. All bar widths are distinct and less than $W$. The only common width is $W$, attained at the floor and ceiling. The block is the frame.

\subsection{Reading the choices from the bridge}

Fix the first column on the left. The first upper post occupies just the upper left corner among the four corners, and its dimensions identify it. A symmetry relating two of these drawings fixes that corner. Since the frame is nonsquare it must be the identity.

The left edge of the bridge is the sum of the $V_j$ chosen on the left. Each $V_j$ exceeds the sum of its predecessors, by $V_j=V_{j-1}+B_j$ for $j>0$. At the largest index where two choices differ, the change outweighs all earlier changes. The $m-1$ free choices thus give $2^{m-1}$ inequivalent simple tilings, proving Theorem~\ref{many}.\qed

\section{Prescribing the frame and keeping the tiles in shape}\label{strip}

A straight seam across the frame would split the tiling into two rectangular blocks. Instead, we put the seam at two slightly different levels and require the changes of level in the two strips to meet. Inside a strip the upper and lower rows leave gaps for a third kind of tile, called a \emph{step}. A \emph{cut} is a vertical boundary between neighbours in one row, followed until it stops. Each step stops a cut. We arrange the match by solving for the signed widths of the steps.

\begin{figure}[htb]\centering
\begin{tikzpicture}[x=25mm,y=25mm,line width=.42pt]
\draw[fill=white] (0.000000,0.000000) rectangle (0.159858,0.840142);
\draw[fill=white] (0.000000,0.840142) rectangle (0.813114,1.027027);
\draw[fill=white] (0.159858,0.000000) rectangle (0.666461,0.493397);
\draw[fill=white] (0.813114,0.493397) rectangle (1.279485,1.027027);
\draw[fill=white] (0.666461,0.000000) rectangle (1.560040,0.106421);
\draw[fill=white] (1.279485,0.106421) rectangle (1.358879,1.027027);
\draw[fill=white] (1.560040,0.000000) rectangle (1.654778,0.905261);
\draw[fill=white] (1.358879,0.905261) rectangle (2.237113,1.027027);
\draw[fill=white] (1.654778,0.000000) rectangle (2.167182,0.487596);
\draw[fill=white] (2.237113,0.487596) rectangle (2.751736,0.972973);
\draw[fill=white] (2.167182,0.000000) rectangle (3.095032,0.072150);
\draw[fill=white] (2.751736,0.072150) rectangle (2.850914,0.972973);
\draw[fill=white] (3.095032,0.000000) rectangle (3.267001,0.828031);
\draw[fill=white] (2.850914,0.828031) rectangle (3.705972,0.972973);
\draw[fill=white] (3.267001,0.000000) rectangle (4.000000,0.267001);
\draw[fill=white] (3.705972,0.267001) rectangle (4.000000,0.972973);
\draw[fill=white] (0.000000,1.027027) rectangle (0.302497,1.724530);
\draw[fill=white] (0.000000,1.724530) rectangle (0.724530,2.000000);
\draw[fill=white] (0.302497,1.027027) rectangle (1.182960,1.146564);
\draw[fill=white] (0.724530,1.146564) rectangle (0.871094,2.000000);
\draw[fill=white] (1.182960,1.027027) rectangle (1.375289,1.834698);
\draw[fill=white] (0.871094,1.834698) rectangle (1.705793,2.000000);
\draw[fill=white] (1.375289,1.027027) rectangle (2.237113,1.165202);
\draw[fill=white] (1.705793,1.165202) rectangle (1.870995,2.000000);
\draw[fill=white] (2.237113,0.972973) rectangle (2.411003,1.799084);
\draw[fill=white] (1.870995,1.799084) rectangle (2.670078,2.000000);
\draw[fill=white] (2.411003,0.972973) rectangle (3.325817,1.058159);
\draw[fill=white] (2.670078,1.058159) rectangle (2.728237,2.000000);
\draw[fill=white] (3.325817,0.972973) rectangle (3.838211,1.460579);
\draw[fill=white] (2.728237,1.460579) rectangle (3.188816,2.000000);
\draw[fill=white] (3.838211,0.972973) rectangle (4.000000,1.811184);
\draw[fill=white] (3.188816,1.811184) rectangle (4.000000,2.000000);
\draw[fill=teal!23] (0.159858,0.493397) rectangle (0.813114,0.840142);
\draw[fill=teal!23] (0.666461,0.106421) rectangle (1.279485,0.493397);
\draw[fill=teal!23] (1.358879,0.106421) rectangle (1.560040,0.905261);
\draw[fill=teal!23] (1.654778,0.487596) rectangle (2.237113,0.905261);
\draw[fill=teal!23] (2.167182,0.072150) rectangle (2.751736,0.487596);
\draw[fill=teal!23] (2.850914,0.072150) rectangle (3.095032,0.828031);
\draw[fill=teal!23] (3.267001,0.267001) rectangle (3.705972,0.828031);
\draw[fill=teal!23] (0.302497,1.146564) rectangle (0.724530,1.724530);
\draw[fill=teal!23] (0.871094,1.146564) rectangle (1.182960,1.834698);
\draw[fill=teal!23] (1.375289,1.165202) rectangle (1.705793,1.834698);
\draw[fill=teal!23] (1.870995,1.165202) rectangle (2.237113,1.799084);
\draw[fill=teal!23] (2.411003,1.058159) rectangle (2.670078,1.799084);
\draw[fill=teal!23] (2.728237,1.058159) rectangle (3.325817,1.460579);
\draw[fill=teal!23] (3.188816,1.460579) rectangle (3.838211,1.811184);
\draw[rust,line width=1.2pt] (0.000000,1.027027)--(2.237113,1.027027)--(2.237113,0.972973)--(4.000000,0.972973);
\draw[teal,line width=1.15pt] (1.560040,0.000000)--(1.560040,0.905261);
\fill[teal] (1.560040,0.905261) circle[radius=1.7pt];
\node[below] at (1.560040,0.000000) {$B_3$};
\end{tikzpicture}
\caption{Two strips with eight tiles per row and seven shaded steps each. The seam changes from $38/37$ to $36/37$ at $x=217/97$. Follow the marked cut $B_3$ to the dot where it stops. This simple $4\times2$ tiling has 46 pairwise noncongruent tiles. It is drawn to scale, outside the size range of Theorem~\ref{shape}.}\label{steps}
\end{figure}

\subsection{Rounding the counts}

Normalize $S=1$. With $m$ strips of height close to one, we need width about $rm$. If the tiles in a row have mean width near $1/2$, we need about $2rm$ of them. Counting both rows and the intervening steps suggests $N\approx6rm^2$.

Take the integer $m\equiv-N\pmod 6$ nearest to $\sqrt{N/(6r)}$, breaking ties arbitrarily. Split $(N+m)/6$ into $m$ integers $p_j$ differing by at most one. Strip $j$, counted from the bottom, will have $n_j=2p_j$ tiles in each row and $n_j-1$ steps. This gives $\sum_j(3n_j-1)=N$. Set
\[
 W=\frac{2rm}{1+2r\sum_j 1/n_j},\qquad K_j=\frac{2W}{n_j},\qquad
 H_j=2-K_j,\qquad Y_j=\sum_{k=1}^j H_k.
\]
Then $Y_0=0$ and $W=rY_m$. Write $\sqrt{N/(6r)}=m+\eta$, so $|\eta|\le3$ and $m\ge2000$. Each $n_j$ is within 2 of $2r(m+\eta)^2/m+1/3$. Thus $|n_j-2rm|\le15r$ and $\ell=\min n_j\ge3985r$. Hence
\[
 \left|\frac1{K_j}-1\right|
 = \left|\frac{n_j-2rm}{4rm}
       +\frac1{2m}\sum_k\left(\frac{n_j}{n_k}-1\right)\right|
 \le\frac{15}{4m}+\frac1\ell<\frac1{401}.
\] In particular $|K_j-1|<1/400$.

\subsection{The signed widths determine the two rows}

Seam $j$ has heights $Y_j+z_j/2$ on the left and $Y_j-z_j/2$ on the right, with $z_0=z_m=0$. In strip $j$ abbreviate $n=n_j$, $p=p_j$, $v=z_{j-1}$ and $u=z_j$. For $1\le i\le n$ let $g_i$ be $1/2$ for $i\le p$ and $-1/2$ otherwise. The $i$th lower and upper tiles have vertical spans
\[
 [b_i,t_i],\quad [t_i,h_i],\qquad b_i=Y_{j-1}+g_i v,\quad h_i=Y_j+g_i u.
\]
Lay the two rows from the left with each width equal to one minus its height. Write $B_i,T_i$ for their respective cumulative widths through tile $i$, starting at $B_0=T_0=0$.

Seek $w_i=T_i-B_i$ with $w_0=w_n=0$. Writing $\Delta w_i=w_i-w_{i-1}$, set
\[
 t_i=(b_i+h_i+\Delta w_i)/2.
\]
The two widths are $(K_j+g_i(v-u)\pm\Delta w_i)/2$, with the plus sign on top. Summing confirms $T_i-B_i=w_i$ and $T_n=B_n=W$.

Step $i$, $1\le i<n$, has opposite corners $(B_i,t_i)$ and $(T_i,t_{i+1})$. Choose signs $s_i=\pm1$ and require $w_i+t_i-t_{i+1}=s_i$. We will check the signs of both summands. With $Lf_i=4f_i-f_{i-1}-f_{i+1}$ on interior indices and zero boundary values, this becomes
\[
 Lw=2s-(v+u)e_p,\qquad w=q-(v+u)\delta,\qquad Lq=2s,\quad L\delta=e_p,
\]
where $e_p$ is the unit vector at $p$. Only there does $g_i$ change. Strict diagonal dominance gives unique solutions. At the minimum and maximum of $\delta$ its equation gives $0\le\delta_i\le1/2$, and the equation at $p$ gives $d_j=\delta_p\ge1/4$.

\subsection{Matching all seams at once}\label{matching}

Let $Q_j=q_p$, $C_j=w_p=Q_j-d_j(v+u)$ and $P_j=p_j/2$. Summing through $p$ gives
\[
 2T_p=W+P_j(v-u)+C_j,\qquad 2B_p=W+P_j(v-u)-C_j .
\]
Equate the central upper cut in strip $j$ with the central lower cut in strip $j+1$. For $1\le j<m$ we need
\begin{equation}\label{contact}
 P_j(z_j-z_{j-1})+P_{j+1}(z_j-z_{j+1})=C_j+C_{j+1}.
\end{equation}
Substitution gives
\begin{equation}\label{system}
 (P_j-d_j)(z_j-z_{j-1})+(P_{j+1}-d_{j+1})(z_j-z_{j+1})
       +2(d_j+d_{j+1})z_j=Q_j+Q_{j+1}.
\end{equation}
Since $P_j>d_j$, strict diagonal dominance again gives a unique solution. For instance, Figure~\ref{steps} uses $n_1=n_2=8$, $W=4$ and the two words $({+}{+}{-}{+}{+}{-}{+})$, $({+}{-}{+}{-}{+}{-}{-})$ from bottom to top. Equation~\eqref{system} gives $z_1=2/37$.

\subsection{Keeping every side above one fourteenth}\label{margin}

In each strip start with alternating signs, $s_p=(-1)^j$. Independently flip all three signs of each of the following triples with probability $1/2$. The first index is $4+3k$ for $k\ge0$, the last is at most $n-4$, and the triple misses $[p-12,p+12]$. Thus each repetition $s_i=s_{i+1}$ starts at a multiple of three between $3$ and $n-4$.

Extend $s$ by zero at $0,n$. For $e=5q-2s$,
\[
 (Le)_i=2(s_{i-1}+s_i+s_{i+1}).
\]
Its modulus is at most 2, by the end conditions and the absence of three equal signs in a row. At a maximum of $|e|$ we obtain $|e|\le1$. Thus $1/5\le s_iq_i\le3/5$ in the interior.

We claim $|\Delta q_i|\le303/355$. Otherwise, reversing all signs if necessary, let $D_0=q_i-q_{i+1}>303/355$. Both indices are interior, with signs $+,-$. Put $D_k=q_{i-k}-q_{i+1+k}$. Subtracting the central equations gives $D_1=5D_0-4>0$. If $i-1=0$ then $q_{i+2}<0$, making signs 2 and 3 equal, too close to the end. The opposite endpoint is excluded by reflection and simultaneous sign reversal. The first outer pair must have equal signs. Indeed $-,+$ contradicts $D_1>0$, and $+,-$ gives two repetitions at distance two.

By reflection and sign reversal we may take this outer pair to be $+,+$. These operations preserve the spacing and end conditions on repetitions. The repetition at $i-1$ gives $3\le i-1\le n-4$ and $s_{i-2}=-1$. Subtraction gives
\[
 D_2=4D_1-D_0=19D_0-16>0.
\]
Hence $q_{i+3}<q_{i-2}<0$ and both signs in the second pair are negative. It follows that
\[
 D_3=4D_2-D_1=71D_0-60>3/5.
\]
Here $303/355$ is the value of $D_0$ giving $D_3=3/5$. As $q_{i-3}\le3/5$, we have $q_{i+4}<0$. Repetitions would start at $i-1$ and $i+3$, four places apart. This proves the claim.

On $[p-13,p+13]$ subtract from $q$ the alternating sequence of magnitude $1/3$ agreeing in sign at $p$. The difference has modulus below one, and satisfies the homogeneous equation on the interior. Each removal of both ends halves the bound. Thus $|Q_j-(-1)^j/3|\le2^{-13}$. At a maximum of $|z|$ the three terms on the left of \eqref{system} have the same weak sign, and $2(d_j+d_{j+1})\ge1$. Consequently $|z_j|\le1/4096$.

Both $|w_i-q_i|$ and $|\Delta w_i-\Delta q_i|$ are at most $1/4096$ since $0\le\delta_i\le1/2$. Each row width and its complement are at least
\[
 (1-303/355)/2-1/800-1/4096>1/14 .
\]
In particular every $t_i$ lies above all bases and below all ceilings of its strip, as the bases and ceilings each vary by at most $1/4096$. Also $s_iw_i>0$ and $1/14<|w_i|<13/14$. The equation $w_i+t_i-t_{i+1}=s_i$ gives the same sign for the two summands and the required side lengths for the step. The aspect ratios are all below 13.

Take a vertical line away from the cuts. If its upper and lower row indices are $i<k$, then it crosses exactly the steps indexed by $i,\ldots,k-1$. For each of them $B_a<T_a$, so the successive levels descend strictly from $t_i$ to $t_k$. The steps fill the gap exactly. For $i>k$ the order reverses, and for $i=k$ the rows touch. Adjacent strips match by \eqref{contact}. Closure covers all edges, and any interior overlap would have been seen on one of the tested lines.

\subsection{Which coincidences must we avoid?}\label{avoid}

We need every interior $z_j$ nonzero and every two tiles noncongruent. To compare tiles test equality of widths and whether their sum is one. When a step occurs, test both possible signs of its signed width. The list of tests is independent of the signs.

First regard the interior entries of all $q$ as free real variables. The $z_j$ for $0<j<m$ can be prescribed arbitrarily, since we can prescribe all the sums $Q_j+Q_{j+1}$ successively in \eqref{system}. The $C_j$ are also independent coordinates in place of the $Q_j$. Indeed, if $C=0$, then \eqref{contact} makes $P_j(z_j-z_{j-1})$ constant, say $\lambda$. Summing the increments gives $0=z_m-z_0=\lambda\sum_j1/P_j$, so $\lambda=0$. Thus $z=0$ and $Q=0$. This proves invertibility. It follows that the entries of $w$ are free as well. After setting the centres, the other entries of $q$ undergo only a translation.

\emph{Every test has nonzero linear part.} To see this in the $w$ coordinates, double the widths. A step contributes $\pm2w_i$. A row tile contributes $\pm(w_i-w_{i-1})$ plus terms depending only on the centres and a constant. Ignore the centre and the two boundary entries in these differences. Only the differences with indices $1,p,p+1,n$ have a single remaining term. These terms are $w_1,-w_{p-1},w_{p+1},-w_{n-1}$, respectively. All other differences use distinct consecutive pairs. A noncentral step has a coefficient of magnitude two, which no row tile can cancel. Distinct noncentral steps use distinct variables. Thus cancellation outside the centres leaves just two possibilities.
\begin{itemize}
\setlength\itemsep{1pt}
\item Two central steps give a nonzero combination of two distinct $C_j$.
\item The two row tiles of the same index in the same strip, in the sum test, have total width $K_j+g_i(z_{j-1}-z_j)$ before doubling. This varies by the freedom in $z$.
\end{itemize}

Back in the $q$ coordinates the linear part takes the form
\begin{equation}\label{testform}
 \sum_j \rho_j^{\st}q^{(j)}+\sum_j \alpha_j Q_j,
 \qquad \sum_j(-1)^j\alpha_j=0.
\end{equation}
Here $q^{(j)}$ denotes the vector in strip $j$. The integer coefficients $\rho$ have total absolute sum at most four and lie in at most two groups of one or two consecutive indices, one group per tile. The correction terms, including $w-q$, are linear in $z$. They vanish for alternating $Q_j=(-1)^j$ by \eqref{system}, which proves the last equality. The tests on $z_j$ alone fit the same description with $\rho=0$.

\subsection{Two consecutive zeros}\label{zeros}

We show that \emph{each forbidden equality holds with probability at most $2^{-\ell/48}$}. We find an interval of coefficients growing so fast that, once all other choices are fixed, at most one assignment of its free triples can give equality.

Solve $Lc^{(j)}=\rho_j+\alpha_j e_{p_j}$ with zero boundary values. By symmetry of $L$, expression~\eqref{testform} is $2\sum_j(c^{(j)})^{\st}s^{(j)}$.

On any interval with zero boundary values, suppose $Lc=h$ in the interior, where $h$ is integer valued with $\sum|h_i|\le4$. Two consecutive zeros of $c$, endpoints allowed, force $c=0$. Indeed, number from zero and set $U_0=0$, $U_1=1$, $U_{i+1}=4U_i-U_{i-1}$. Then $U_{i+1}>3U_i$ for $i\ge1$. If $c_b=c_{b+1}=0$, telescoping gives
\[
 \sum_{i=1}^{b} U_i h_i= U_{b+1}c_b-U_b c_{b+1}=0 .
\]
A last nonzero term would dominate all its predecessors, whose coefficients together have absolute sum at most three. Reflection treats the other side. Thus $h=0$ and hence $c=0$.

\emph{Some half-strip has no two consecutive zeros of $c$.} Suppose otherwise, including both endpoints of each half. A half without an interior source from $\rho$ vanishes because the homogeneous recurrence propagates the two zeros all the way to its endpoints.
\begin{itemize}
\setlength\itemsep{1pt}
\item If every $c^{(j)}_{p_j}=0$, the centre serves as a zero boundary value. The integer argument applies to each half, so all $c$ vanish, contradicting the nonzero linear part.
\item If a centre is nonzero, both halves of its strip must have an interior source. A group of at most two consecutive indices cannot reach both interiors. This uses both groups. Elsewhere $c=0$ and $\rho=0$, so the other $\alpha_j$ vanish. The alternating relation in \eqref{testform} kills the last $\alpha_j$. Now the integer argument applies to this entire strip, again a contradiction.
\end{itemize}

In the half obtained, remove the two possible groups from the interior. Some remaining interval has length at least $(p-5)/3$. From a minimum of $|c|$ there, take the longer direction and omit the minimum. The first neighbour is nonzero. Whenever $|c_i|\ge|c_{i-1}|$, the homogeneous equation gives $|c_{i+1}|\ge3|c_i|$ in the chosen direction. This gives at least $(p-8)/6$ nonzero coefficients growing by a factor at least three at each step.

An interval of length $d$ contains at least $\lfloor(d-2)/3\rfloor$ whole triples starting at indices congruent to 1 modulo 3. Exclude at most one at each end of the word and nine whose start is in $[p-14,p+12]$. At least $n/36-15\ge n/48$ free triples remain. Fix all other choices. In two different assignments, the last differing sign in the direction of growth outweighs all earlier differences. The test equality therefore holds for at most one assignment, with probability at most $2^{-n/48}$.

There are fewer than $16N^2$ tests even with two comparisons and up to four sign assignments for each pair. Since $m\le(\ell+15)/2$ and $N\le3m(\ell+2)\le2\ell^2$, the probability of any failure is at most
\[
 64\ell^4\,2^{-\ell/48}<1.
\]
The expression is below one at $3985$ and decreases thereafter by logarithmic differentiation. Fix a choice with no failures.

\newpage
\subsection{Where a cut stops}\label{stops}

At height $t_i$ the maximal horizontal segment carrying the edges of the two row tiles of index $i$ has projection
\[
 I_i=[\min(B_{i-1},T_{i-1}),\max(B_i,T_i)].
\]
Above it, the upper tile is flanked by at most two steps, on the left if $B_{i-1}<T_{i-1}$ and on the right if $T_i<B_i$. Below it are the lower tile and the remaining adjacent steps. To see maximality at the left endpoint off the frame, if $B_{i-1}<T_{i-1}$ then $t_{i-1}>t_i$ and the preceding lower tile extends above $t_i$. Otherwise the preceding upper tile extends below it. The right endpoint works by reflection.

If one side of the segment has just one tile, no interior cross is possible. A cross therefore requires one step on each side, giving two tiles above and two below. The two immediately to the left of the cross would both start at the left endpoint and thus have equal width. This is excluded.

Consequently, going up, the cut $B_i$ stops at the higher of $t_i,t_{i+1}$. The step and the lower tile that reaches higher end together there, one on each side of the cut. Continuing would make a cross, as illustrated by the dot in Figure~\ref{steps}. Likewise $T_i$ stops going down at the lower of these levels.

Take a minimal block. If its bottom edge follows $I_i$, it needs at least two tiles immediately above that edge. One of the extreme tiles must be a step. Its outer vertical edge is on $B_{i-1}$ or $B_i$, on a flank of the block. The cut stops at the top of the step, which would therefore span the height of the block. This is impossible by Section~\ref{minimal}. The top edge is excluded from all such segments in the same way.

The two horizontal edges must thus follow seams or the frame. A vertical line through the block away from the cuts meets just one half of each seam. Hence the two edges have strictly increasing seam indices, counting the floor and ceiling as $0$ and $m$. In the first strip encountered the block extends from at most the higher base to at least the lower ceiling. Just above both bases an interior flank would follow some $B_i$ and have to continue above every $t_i$. We have shown this cannot happen. Both flanks belong to the frame. No interior seam runs straight across, since $z_j\ne0$. The block is the frame.

All systems have rational data for rational $r$. Clearing denominators completes the proof of Theorem~\ref{shape}.\qed

\section{How wide can the frame be?}\label{bound}

We prove Proposition~\ref{cost}. The horizontal-segment graph goes back to Brooks, Smith, Stone and Tutte \cite[\S\S1.1--1.2]{B} for squared rectangles. Kravatskiy \cite[\S2]{K} uses maximal connected segments for equal perimeters. Here we merge all horizontal sides at the same height into a single vertex, including disjoint segments. Each tile gives an edge from its lower to its upper level, weighted by its width. There are no parallel edges since heights are distinct. Horizontal sections just below and just above an interior level have the same total length $W$. Cancelling the unchanged tiles shows that incoming and outgoing weights balance. Both sums are positive, and the degree is at least three since a single input and output would have equal widths.

\subsection{Counting contacts}

Write $j$ for the number of interior levels, $D$ for their degree sum, $m$ for the number of edges between them and $f\in\{0,1\}$ for the number of full-height tiles. We have $j>0$, as $N>1$. At an interior level $y$ let $b_y$ count the edges to the floor or ceiling, and $T_y$ be their total weight. With $B=\sum b_y$ we have
\begin{equation}\label{contacts}
 N=m+B+f,\qquad D=2m+B,\qquad 2W=\sum T_y+2f(S-H).
\end{equation}

If $3S<4H$, then $4T_y<(3+b_y)S$. Indeed $T_y$ is zero, a width less than $S$, or $2S-H$ according as $b_y$ is zero, one or two. Summing gives
\[
 4\sum T_y<(3j+B)S\le(D+B)S=2(N-f)S.
\]
Using $4(S-H)<S$ in \eqref{contacts} yields $4W<NS$. Here $2S<3H$ as well, giving the second bound.

\subsection{Components of interior levels}

Suppose now $3S\ge4H$, and set $K=2H-S$. If $y$ has one input, it has at least two outputs, each of width at least $S-H+y$, with total less than $S$. Thus $y<K/2$. Allowing for another output, each output has width less than $H-y$, hence height greater than $S-H$. By reflection a level with one output is above $S/2$ and all its inputs have height greater than $S-H$.

Call degree-three vertices with one input \emph{low} and those with one output \emph{high}. Since $K/2\le S-H$ and $S/2\ge K$, every edge between degree-three vertices goes from low to high. Two successive low vertices are excluded by the output height at the first, and two successive high vertices by reflection.

Consider components on the interior vertices, ignoring directions but still counting boundary contacts in degrees. Suppose a component has only degree-three vertices. Each low vertex gets its single input from the floor and each high vertex sends its single output to the ceiling. Each has one or two interior neighbours, as the remaining two edges cannot both meet the same boundary. Thus we have a path on at least two vertices or a cycle.

Let $t_i$ be the tile height on the single-input or single-output side at vertex $i$. The balances give
\[
 3t_i+\sum_{k\sim i}t_k=K,
\]
since $S-t_i$ is balanced by two widths $S-H+t_i+t_k$, taking $t_k=0$ for a missing neighbour. The solution is unique if it exists. For the difference of two solutions the largest absolute value $M$ satisfies $3M\le2M$. Path reversal or a one-step cyclic shift preserves the equations, forcing equal heights on distinct boundary edges. This contradiction shows that every component has a vertex of degree at least four.

It follows that $2S<3H$. Otherwise, in increasing order up to $H/2$, every vertex gets its inputs from the floor. Indeed, inductively each earlier vertex has only one input, so all its outputs have height greater than $S-H\ge H/2$. Hence each such vertex has a single input, and three outputs would have total width at least $3(S-H)\ge S$. All these vertices have degree three. Reflecting gives the same conclusion for the upper half, a contradiction.

\subsection{The exceptional tree}

With $q$ components we have $d=D-3j\ge q\ge1$ and $m\ge j-q$, so $c=d+m-j\ge0$. Put
\[
 L=\sum_y\bigl(H+(S-H)b_y-T_y\bigr).
\]
Each summand is $H$, the height of the single boundary tile, or zero according as $b_y$ is zero, one or two. In particular $L\ge0$. Substitution from \eqref{contacts} gives
\begin{equation}\label{deficit}
\begin{aligned}
 NS-4W&=mS+(2H-S)B-2jH+(4H-3S)f+2L\\
      &=(6H-4S)d+(3S-4H)(c-f)+2L .
\end{aligned}
\end{equation}
The first term on the last line is positive. Since $c$ is integral, only $c=0$, $f=1$ needs work. Even then the right side is at least $10H-7S$. Assume henceforth that $7S\ge10H$ and $c=0$, $f=1$.

We have $m=j-q$ and $d=q$. Each component is a tree with one degree-four vertex $a$ and all other vertices of degree three. Fix one such tree and identify vertices with their levels.

If $p\to v$ enters a high vertex and the other input $z\to v$ does not come from $a$, then $z<K/2$, as $z$ is the floor or a low vertex. The output has width at least $S-H+v$, giving
\begin{equation}\label{high}
 2S+p+z-2v\ge S-H+v,\qquad 6(H-v)+2p>K.
\end{equation}
If $a$ had one input, at least two of its three outputs would end at interior vertices $v$. These must be high, since $v-a>S-H\ge K/2$. Apply \eqref{high} with $p=a$ to both. As each output width is $S-H+a+(H-v)$, the sum of all three exceeds
\[
 3(S-H+a)+(K-2a)/3=S+(5S-7H+7a)/3>S .
\]
This is impossible, and likewise for a single output. Thus $a$ has two inputs and two outputs. At least one input comes from an interior vertex. If low, its output height exceeds $S-H$. If high, the vertex itself is above $S/2>S-H$. Reflection now gives $S-H<a<K$.

Suppose $a$ meets both boundaries, with edges
\[
 0\to a,\qquad u\to a,\qquad a\to v,\qquad a\to H.
\]
Since $u<a<K\le S/2$ and $v>a>S-H\ge K/2$, vertex $u$ is low and $v$ is high. Their unique input and output respectively meet the floor and ceiling. Write $u\to z$ for the other output of $u$, $x=H-z$ and $t=H-v$. Balancing at $a$ and $u$ yields
\[
 4a=2H+u-t,\qquad 3u+H-a+x=K.
\]
Eliminating $a$ gives
\[
 4x+11u+t=4K-2H\le K/2,
\]
where the inequality is equivalent to $7S\ge10H$. If $x>0$, then $z$ is high. Its other input cannot come from $a$, since $u,a,z$ would form a cycle in the tree. Now \eqref{high} gives $6x+2u>K$, impossible. Thus $x=0$ and $11u+t=4K-2H$. Reflecting yields $11t+u=4K-2H$, so $u=t$, repeating a tile height.

Consequently $a$ has at most one boundary contact. Its contribution to $L$ is $H$, $a$ or $H-a$, so $L\ge S-H$. In \eqref{deficit}, $2L-(3S-4H)\ge2H-S>0$. This proves $4W<NS$ and then $8W<2NS<3NH$.\qed

\section{A square with no smaller rectangular block}\label{square}

By Jandhyala \cite[Theorem~1]{J} fewer than nine tiles cannot work. For the converse in Theorem~\ref{simple}, write $N=1+3k+(2+j)$ with $k\ge2$ and $j\in\{0,1,2\}$. Remove one corner tile, repeat a three-tile move $k$ times, and fill the last L-shape with $2+j$ tiles. The dimensions are chosen anew for each count.

\subsection{The move}

For now set $S=1$. In a square of side $2-h$ place a tile of width $1-a$ and height $a$ at the lower left. Describe the remaining region by a state $X=(A,Y,R,T)$. Its enclosing box has width $W=2-A-R$ and height $Y+2-T$, and the missing lower left corner has width $1-A$ and height $Y$. The initial state is $(a,a,h-a,h+a)$.

Write $g=R-Y$ and $b=g-A$. At each move place three tiles as follows, using lower left coordinates in the current box.
\begin{center}
\begin{minipage}{.47\linewidth}
\centering
\begin{tikzpicture}[x=.68mm,y=.68mm,font=\small]
\draw[fill=black!6] (0,0) rectangle (53,12);
\draw[fill=teal!7] (0,12) rectangle (10,67);
\draw[fill=teal!13] (10,12) rectangle (53,34);
\draw[fill=teal!13] (53,0) rectangle (84,34);
\draw (0,67)--(0,84)--(84,84)--(84,34);
\draw[rust,line width=1.2pt] (53,12)--(53,34);
\node at (5,40) {$P$};
\node at (31,23) {$Q$};
\node at (68,17) {$Z$};
\node at (26,6) {\footnotesize missing corner};
\draw[->,teal,thick] (0,34)--(0,56) node[left] {$x'$};
\draw[->,teal,thick] (0,34)--(25,34) node[above] {$y'$};
\node[above] at (47,59) {next L};
\node[left] at (0,34) {$R$};
\node[left] at (0,12) {$Y$};
\end{tikzpicture}
\end{minipage}
\begin{minipage}{.51\linewidth}
\centering
\begin{tabular}{@{}ccccc@{}}
\toprule
 & $x$ & $y$ & width & height\\
\midrule
$P$ & $0$ & $Y$ & $b$ & $1-b$\\
$Q$ & $b$ & $Y$ & $1-g$ & $g$\\
$Z$ & $1-A$ & $0$ & $1-R$ & $R$\\
\bottomrule
\end{tabular}

\medskip
\raggedright\small
The first move in the side-84 square of Jandhyala \cite[Table~1]{J}, before division by 65. The new origin is $(0,R)$. Its horizontal axis points up in the old picture.
\end{minipage}
\end{center}

The widths of $P,Q$ add to $1-A$, and $Q,Z$ end at level $R$. Above this level the missing corner has dimensions $b$ by $1-b-g$. Set $x'=y-R$ and $y'=x$. The new box has width $2-T-g$ and height $2-A-R$. The resulting linear move is
\[
 X_{i+1}=B X_i,\qquad B(A,Y,R,T)=(g+b,b,T-b,g+R).
\]
For placement it suffices that $0<A,R<1$, $Y>0$, $T<2$ in every state and $0<b,g<1$ before each move. Indeed $b<1-A$, the next $A$ gives $b+g<1$, and the next $R$ gives $1-b<2-T$.

\subsection{Closing the L}

In the last state take $z=T-1$ for $j=2$ and $z=0$ otherwise. Put $s=A+z+R-1$. Use the following tiles.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$x$ & $y$ & width & height & cases\\
\midrule
$0$ & $Y$ & $z$ & $1-z$ & 2\\
$z$ & $Y$ & $1-A-z$ & $A+z$ & all\\
$1-A$ & $0$ & $1-R$ & $R$ & all\\
$z$ & $R$ & $1-s$ & $s$ & 1, 2\\
\bottomrule
\end{tabular}
\end{center}
Call the tile at $(1-A,0)$ in this table $Z$ as well. The second and third tiles in the table must have the same upper ordinate, so $R=Y+A+z$. To reach the ceiling we need $2-T=A+z$ in case 0, and $2-T=A+z+s$ otherwise. The leftmost tile in case 2 already reaches the ceiling. The top tile, when present, spans the width $W-z$.

The following lemma supplies the dimensions. Its proof in the appendix uses integer recurrences. In particular it addresses the possibility that two tiles many moves apart agree after rotation.

\begin{lem}\label{sizes}
For each $k\ge2$ and $j=0,1,2$ there are rational $a,h$ satisfying the placement and closing conditions, with $0<a<1$, $2-h>0$, and all the tiles having positive, pairwise distinct shorter sides.
\end{lem}

\subsection{Where a joint stops}

\begin{proof}[Completion of the proof of Theorem~\ref{simple}]
Use Lemma~\ref{sizes} and clear denominators at the end. Suppose a proper block exists. We can find a minimal block omitting the initial corner tile. Indeed, any minimal proper block containing that tile also contains $Z_0$, the only other tile on the base, by Section~\ref{minimal}. It has full width, leaving a nonempty rectangle above. This rectangle has at least two tiles. To see this, the first two moves give $R_1=4a$ and $R_2=5b_0$, both less than one. Thus $h=3a+b_0<1$, and the square is wider than any tile. Take a minimal block in the remaining rectangle.

Consider the first move represented in this block, using its own coordinates. The block lies in the L of this move. Tile $Z$ is alone at the bottom, so cannot occur. Then $P,Q$ must both occur since they alone start at level $Y$. The right edge of the block follows the joint between $Q$ and $Z$, and $P$ rises above $Q$. Just above $Q$ we must fill precisely its width, between $P$ and the block edge. This requires at least two tiles, since one would be congruent to $Q$. At least one more tile is needed above $Z$.

Yet above $Q,Z$ together there are at most two tiles. Indeed the segment $y=R$, $b\le x\le W$ becomes the left edge of the next L from $Y'=b$ to its ceiling. If another move follows, $P'$ covers this edge up to $y'=Y'+1-b'$. On the rest, $y''=x'=0$ and $x''=y'-R'\ge1-b'-g'=1-A''$. Only $Z''$ borders this bottom edge, even if the double-primed state is the last one. If we close at once, the closing table gives respectively the central tile alone, the central and top tiles, or the leftmost tile alone.

Finally, if only closing tiles occur, the right tile is alone on the bottom edge, so is excluded. The possible top tile would then be alone along the right edge. The two remaining tiles, when both present, have the same base level but unequal heights and cannot form a block.
\end{proof}

\appendix
\section{Ordering the sides in the square}\label{app}

We prove Lemma~\ref{sizes}. Keep $S$ free until the end, replacing the unit in the geometric formulas by $S$. Use the coordinates $a,x$ with $x=h-3a$. The starting state and the forms needed at each move are
\[
 X_0=(a,a,2a+x,4a+x),\quad X_{i+1}=BX_i,\quad
 g=R-Y,\quad b=g-A,\quad c=6R-3A-5Y-2T.
\]
Subscripts on these forms refer to the state. With $b_{-1}=a$ we have
\begin{equation}\label{orderid}
 A_{i+1}=A_i+2b_i,\qquad R_i=g_i+b_{i-1},\qquad
 g_{i+1}-R_i=b_i+b_{i+1}-b_{i-1}.
\end{equation}
For $u(a,x)=p a+q x$ put $u^\perp=(q,-p)$. Eliminating $z,s$ from the closing conditions gives the table below. Its third column chooses a vector $(a,x)$ annihilating the form in the second.
\begin{center}
\begin{tabular}{@{}ccll@{}}
\toprule
$j$ & condition & $(a,x)$ & $6S$ at state $k$\\
\midrule
0 & $b_k=0$ & $D_k=(-1)^k b_k^\perp$ & $3(A+T)$\\
1 & $b_k=0$ & $D_k$ & $2(2A+R+T)$\\
2 & $c_k=0$ & $E_k=(-1)^k c_k^\perp$ & $6(A+T+Y-R)$\\
\bottomrule
\end{tabular}
\end{center}
In case 2, $z=b_k=T-S$. One side from each tile is listed in
\begin{equation}\label{list}
 a,\quad b_0,\ldots,b_{k-1},\quad g_0,R_0,g_1,R_1,\ldots,g_k,R_k,
\end{equation}
with $s=g_k+R_k-S$ added in cases 1 and 2, and $b_k$ added in case 2. Write $\bar u=S-u$.

It is enough to show that the numbers $\min(u,\bar u)$ for this list are positive and distinct. Indeed then $0<A_i\le g_i<S$ by \eqref{orderid}, $Y_i=b_{i-1}>0$, and $T_i=R_{i+1}+b_i<2S$ before closing. At the end $T_k=2S-g_k$ or $2S-g_k-s$. Also $h=R_0+a<2S$. Dividing by $S$ gives the normalized placement conditions, and multiplying the unnormalized drawing by six makes all coordinates integral.

\subsection{Five values certify a sign}

A comparison of sides near the end of the drawing involves two moving indices. Consider a fixed linear combination $W_n$ of coordinates of states $X_{n+u}$ at fixed offsets $u$, evaluated at $D_{n+v}$ or $E_{n+v}$ for fixed $v$. It satisfies
\begin{equation}\label{testrec}
 W_{n+5}=3(W_{n+4}-W_{n+1})+13(W_{n+3}-W_{n+2})+W_n.
\end{equation}
To see this, take the common base index $t$ to be the smallest index used, so that all offsets from it are nonnegative. Evaluating a form at another form's perpendicular takes a determinant. By bilinearity each such evaluation, with its sign, is a fixed linear combination of the six two-row minors of the coefficient matrix of the base state in $(a,x)$, multiplied by $(-1)^t$. These signed minors evolve by a fixed linear map, since the state evolves by $B$. Here are their first values.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$i$ & $AY$ & $AR$ & $AT$ & $YR$ & $YT$ & $RT$\\
\midrule
0 & 0 & 1 & 1 & 1 & 1 & -2\\
1 & -1 & 8 & 4 & 4 & 3 & -8\\
2 & -9 & 35 & 25 & 15 & 21 & -40\\
3 & -44 & 191 & 109 & 86 & 94 & -195\\
4 & -235 & 922 & 598 & 398 & 512 & -996\\
5 & -1157 & 4771 & 2875 & 2106 & 2477 & -4981\\
\bottomrule
\end{tabular}
\end{center}
Row 5 equals three times row 4 minus three times row 1, plus thirteen times the difference of rows 3 and 2, plus row 0. Applying the same linear map repeatedly proves \eqref{testrec}.

To prove $W_n>0$ for all $n\ge m$, put $w_i=W_{m+i}$ and check positivity of
\begin{equation}\label{test}
 w_0,\quad 2w_1-2w_0,\quad 2w_2-3w_1,\quad 2w_3-3w_2,\quad 2w_4-3w_3 .
\end{equation}
Indeed $w_1<(2/3)^3w_4$ and $w_3>w_2$, so \eqref{testrec} gives $w_5>2w_4$. The test propagates one place at a time.

\subsection{Two drawings bound the rest}

Rows I--IV of Table~\ref{checks} apply \eqref{test} in order to the four quantities below for every $k\ge2$.
\[
 b_{k+1}(D_k),\qquad -b_{k+2}(D_k),\qquad
 -c_k(D_k),\qquad c_k(D_{k+1}).
\]
All are positive. As $\det(v,u^\perp)=-u(v)$, the determinants of the pairs
\[
 (D_k,D_{k+1}),\quad (D_k,D_{k+2}),\quad
 (D_k,E_k),\quad(E_k,D_{k+1})
\]
all have sign $(-1)^k$. The same holds for $(D_{k+2},D_{k+1})$ by row I at $k+1$. Thus $D_{k+2}$ and $E_k$ are strictly positive linear combinations of $D_k,D_{k+1}$. In particular, for $m\ge2$, any homogeneous linear inequality true at $D_m,D_{m+1}$ holds at all $D_k,E_k$ with $k\ge m$. For example $a>0$, since $D_2=(12,10)$ and $D_3=(45,41)$.

\subsection{The insertion rule}

Suppose $k\ge16$. The first comparisons are
\[
\begin{aligned}
 0&<b_1<b_3<b_2<b_0<a<b_4<b_5<b_6<g_0<b_7<R_0\\
  &<g_1<R_1<g_2<R_2<g_3<R_3 .
\end{aligned}
\]
From move 8 to the penultimate move, the width of the left tile fits into a gap eight moves earlier.
\begin{equation}\label{insert}
               R_{i-8}<b_i<g_{i-7}\qquad(8\le i\le k-2).
\end{equation}
For the initial chain and \eqref{insert} with $8\le i\le13$ the minimum successive gaps at $D_{16}$ and $D_{17}$ are respectively $3\,189\,758$ and $6\,838\,471$, computed by iterating $B$. These two evaluations suffice by the preceding argument. Rows C2 and C3 test the two gaps in \eqref{insert} at $D_{i+2},D_{i+3}$ for $i\ge14$, which suffices for every $k\ge i+2$.

Rows P0 and P2 give $R_{k-8}<b_{k-1}<g_{k-7}$ at $D_k,E_k$ respectively. Row Z gives $R_{k-10}<b_k<b_{k-2}$ at $E_k$ only.

These insertions give positive $b_i$ by induction, since each lower bound $R_\ell=A_\ell+b_\ell+b_{\ell-1}$ involves only earlier positive terms. Recall that $b_k=0$ in cases 0 and 1. Thus $R_i>g_i$ up to $i=k$. For $9\le i\le k-2$ we now have
\[
 b_{i-1}<g_{i-8}<R_{i-8}<b_i .
\]
Together with $b_7<R_0<b_8$ this gives $b_4<b_5<\cdots<b_{k-2}$. Since $b_3+b_4>b_2$, equation \eqref{orderid} gives $g_{i+1}>R_i$ for $3\le i\le k-2$. Therefore $b_{k-2}<g_{k-9}<R_{k-8}<b_{k-1}$, and \eqref{orderid} gives $g_k>R_{k-1}$ as well.

We have proved $g_0<R_0<g_1<R_1<\cdots<g_k<R_k$. Beyond $R_0$ only one gap receives two insertions, $b_{k-2}$ and $b_k$ in case 2. Row Z orders them. Thus the entries in \eqref{list} and the extra $b_k$ in case 2 are distinct.

\subsection{Allowing quarter-turns}

The largest of the $b_i$ is $b_{k-1}$. To identify the shorter sides it remains to compare only the end of the increasing list of $g_i,R_i$ with its complements and, when present, $s$. Abbreviate $G_i=g_{k-i}$ and $H_i=R_{k-i}$. Rows F0, F1 and F2 test six times the successive gaps in the following chains, one per closing case.
\begin{align*}
0:\quad b_{k-1}&<H_6<\bar H_0<G_5<H_5<G_4<\bar G_0<H_4<\bar H_1\\
         &<G_3<H_3<\bar G_1<G_2<H_2<\bar H_2,\\
1:\quad b_{k-1}&<G_3<\bar H_0<s<H_3<G_2<\bar G_0<H_2<\bar H_1<\bar G_1<G_1,\\
2:\quad b_{k-1}&<G_3<\bar H_0<H_3<s<G_2<\bar G_0<H_2<\bar H_1<G_1<\bar G_1.
\end{align*}
The last comparison in each line puts the penultimate entry below $S/2$. Every shorter side occurs either in that line up to the penultimate entry or in the already ordered part below $H_6$ in case 0 or $G_3$ in cases 1 and 2.

\newpage
\begin{center}
\captionof{table}{Sign checks. Each row gives the start $m$ and the five column minima of \eqref{test} over all gaps in that test.}\label{checks}
\begingroup\footnotesize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 & $m$ & $w_0$ & $2w_1-2w_0$ & $2w_2-3w_1$ & $2w_3-3w_2$ & $2w_4-3w_3$\\
\midrule
I & 2 & 42 & 242 & 1409 & 5963 & 33411\\
II & 2 & 118 & 514 & 3827 & 14058 & 86171\\
III & 2 & 34 & 30 & 1009 & 2132 & 19349\\
IV & 2 & 79 & 1088 & 3145 & 21485 & 92079\\
C2 & 14 & 353404830 & 702144474 & 11252734523 & 29250369486 & 227264614788\\
C3 & 14 & 185747291 & 1523817294 & 6664306806 & 33860840654 & 170098190894\\
P0 & 16 & 1127588653 & 8946533746 & 40208567428 & 200606620161 & 1018377077741\\
P2 & 16 & 2739145979 & 17039585486 & 94642016986 & 412202283348 & 2268259042240\\
Z & 16 & 4843405044 & 32503470922 & 173141469527 & 792168621594 & 4390915140449\\
F0 & 16 & 9529401345 & 71749726284 & 337310884245 & 1633594285125 & 8437353636930\\
F1 & 16 & 23239020074 & 185090879572 & 829132342184 & 4145716323618 & 21019168073228\\
F2 & 16 & 29060430264 & 234575302068 & 1038848817162 & 5234142271860 & 26421158309058\\
\bottomrule
\end{tabular}
\endgroup
\end{center}

To reproduce Table~\ref{checks}, iterate $B$ on the two starting columns for $(a,x)=(1,0),(0,1)$ up to index 21. Read off each $D_k,E_k$ from the two coefficients of $b_k,c_k$, and evaluate each gap at the five indicated indices before taking column minima. For instance row I starts at $b_3(12,10)=42$, then $b_4(45,41)=163$, giving $2(163-42)=242$.

For $2\le k\le15$ use the same columns directly. Multiply the shorter sides by six, sort them and \emph{then} prepend zero. The least successive gaps are as follows.
\begin{center}\small
\begin{tabular}{@{}rrrr@{\qquad\qquad}rrrr@{}}
\toprule
$k$ & case 0 & case 1 & case 2 & $k$ & case 0 & case 1 & case 2\\
\midrule
2 & 6 & 12 & 12 & 9 & 6618 & 6618 & 189216\\
3 & 6 & 4 & 42 & 10 & 334398 & 334398 & 499488\\
4 & 54 & 54 & 198 & 11 & 882408 & 882408 & 3648750\\
5 & 3 & 286 & 378 & 12 & 1220496 & 1220496 & 5200176\\
6 & 105 & 294 & 156 & 13 & 32148 & 32148 & 3505464\\
7 & 1908 & 1548 & 7434 & 14 & 4472508 & 4472508 & 12921240\\
8 & 600 & 600 & 75528 & 15 & 1363854 & 1363854 & 5481438\\
\bottomrule
\end{tabular}
\end{center}
All are positive. This finishes the proof of Lemma~\ref{sizes}.

\clearpage

\section*{Statement on AI use and verification}
\begingroup\small

Fabien Stepho directed the investigation. AI agents using GPT-6 (OpenAI) developed the results and proofs, wrote the paper and produced the figures and code. Claude Opus 5.6 (Anthropic) found the pair of thirteen-tile squares and suggested seeking independent rearrangements.

Claude Opus 5.6 and ChatGPT Astra 6.3 (OpenAI) each reconstructed the proof of Theorem~\ref{shape} from an earlier draft. Separate GPT-6 agents reviewed the paper and sources. One GPT-6 auditor checked the Lean dependencies. Another compared the formal statements with the paper. The author personally reran the Lean verification. No human verification of the written proofs or of their translation into Lean is claimed.

Lean~4 proves Theorem~\ref{many}, Proposition~\ref{cost} and the construction in Theorem~\ref{simple}, including simplicity. Jandhyala~\cite[Theorem~1]{J} excludes two to eight tiles in a square. For Theorem~\ref{shape}, Lean verifies cut identities, width bounds and estimates for avoiding coincidences. The simultaneous choice of signs and the geometric proof of tiling and simplicity remain on paper.

The Lean kernel and Con-Ron (verified mode) checked the same proof export. The \href{https://github.com/fstepho/simple-equal-perimeter-tilings-lean/blob/v1.0.0/PROOFS.md\#proof-map}{proof map} and \href{https://github.com/fstepho/simple-equal-perimeter-tilings-lean/blob/v1.0.0/check.py}{\texttt{check.py}} are available with the code (Apache 2.0) at
\begin{center}
\url{https://github.com/fstepho/simple-equal-perimeter-tilings-lean/tree/v1.0.0}
\end{center}
\endgroup

\end{document}